\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{aliascnt}

\usepackage{xcolor}
\usepackage{enumitem}

\usepackage{natbib}
\usepackage{xurl}
\usepackage[
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black
]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}

\hypersetup{
  pdftitle={A power saving for the additive energy of smooth numbers},
  pdfauthor={Mark Kim}
}

\crefname{theorem}{theorem}{theorems}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{lemma}{lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{proposition}{propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{corollary}{corollaries}
\Crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{definition}{definitions}
\Crefname{definition}{Definition}{Definitions}
\crefname{remark}{remark}{remarks}
\Crefname{remark}{Remark}{Remarks}
\crefname{example}{example}{examples}
\Crefname{example}{Example}{Examples}
\crefname{section}{section}{sections}
\Crefname{section}{Section}{Sections}
\crefname{subsection}{section}{sections}
\Crefname{subsection}{Section}{Sections}
\crefname{figure}{figure}{figures}
\Crefname{figure}{Figure}{Figures}
\crefname{table}{table}{tables}
\Crefname{table}{Table}{Tables}
\crefname{appendix}{appendix}{appendices}
\Crefname{appendix}{Appendix}{Appendices}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}

\aliascntresetthe{corollary}

\theoremstyle{definition}

\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}

\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}

\newaliascnt{example}{theorem}

\aliascntresetthe{example}

\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\Sp}{\mathcal S}
\newcommand{\F}{\mathcal F}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\A}{\mathcal A}
\newcommand{\e}{\mathrm e}
\newcommand{\E}{\mathbb E}
\newcommand{\ring}{\Z/q\Z}
\DeclareMathOperator{\ord}{ord}
\title{A power saving for the additive energy of smooth numbers}
\author{Mark Kim\thanks{\small{Corresponding author e-mail: m7db@mail.ru}}\\\small{Independent researcher}\\[0.5ex]}
\date{December 22, 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $\Psi(T,y)$ count the positive integers up to $T$ with no prime factor exceeding $y$. For $y=(\log T)^K$ and every fixed $K>1$, I prove that the number of ordered solutions to $n_1+n_2=n_3+n_4$ among these integers is at most $\Psi(T,y)^3 T^{-\sigma_K}$ for some $\sigma_K>0$. The saving is uniform for $K$ in compact subintervals of $(1,\infty)$. The proof uses a squarefree divisor of $n_4$ as a modulus. Two applications of the Balog--Szemer\'edi--Gowers theorem allow the use of a sum--product estimate for the residues of pairs of smooth factors. As an application, for $H=\exp((\log X)^{1/2+\gamma})$ with $0<\gamma<1/2$, I find in every $(x,x+H]$, $X\le x\le2X$, integers whose $Z$-smooth part exceeds $HZ^c$, where $Z=\exp((\log H)^{1/2+\eta})$ and $c,\eta>0$ are absolute constants.
\end{abstract}

\medskip
\noindent\textbf{Keywords:} smooth numbers; additive energy; sum--product estimates; short intervals.

\noindent\textbf{2020 Mathematics Subject Classification:} 11N25, 11B30, 11L07.

\newpage
\tableofcontents
\newpage

% ============================================================
\section{Introduction}\label{sec:intro}
% ============================================================

Let $P^+(n)$ denote the largest prime factor of a positive integer $n$, with $P^+(1)=1$. Write
\[
 S(T,y)=\{n\in\Z:1\le n\le T,\ P^+(n)\le y\},\qquad \Psi(T,y)=|S(T,y)|.
\]
For a finite subset $A$ of an abelian group, let $E_+(A)$ count the ordered quadruples in $A^4$ satisfying $a_1+a_2=a_3+a_4$. If the operation is written multiplicatively, I use $E_\times(A)$ instead. The elementary bound $E_+(A)\le |A|^3$ follows by fixing three entries. The question here is whether smooth numbers admit a power saving over this bound throughout the polylogarithmic range.
\begin{theorem}\label{energy}
Fix $1<K_-<K_+<\infty$. There exists $\sigma=\sigma(K_-,K_+)>0$ such that for all sufficiently large $T$ and all $y$ with $(\log T)^{K_-}\le y\le(\log T)^{K_+}$,
\begin{equation}\label{en}
                  E_+(S(T,y))\le\Psi(T,y)^3T^{-\sigma}.
\end{equation}
\end{theorem}

\citet*[Corollary~1.4]{MS} obtained a power saving for $y=(\log T)^{K+o(1)}$ with fixed $K>12$. \citet*[Theorem~1.1]{HMS} proved
\[
 E_+(S(T,y))\ll \Psi(T,y)^3\exp(-c\log T/\log\log T)
\]
throughout $c_0\log T\le y\le(\log T)^{K_+}$, for fixed $c_0>0$ and $K_+>1$, with $c>0$ depending on these parameters. They note \citep[Section~1.3]{HMS} that a power saving is expected for fixed $K>1$. \Cref{energy} gives such a saving, in particular when $1<K\le12$. It does not cover $K$ tending to $1$, nor does it give the conjectural order $\Psi^2+\Psi^4/T$. I make no comparison of the numerical exponents in the range $K>12$.

To see two consequences, put $S=S(T,y)$ and $\Psi=|S|$. Cauchy--Schwarz gives $|S+S|\ge\Psi^4/E_+(S)\ge\Psi T^\sigma$. Also, for nonzero integers $a_1,a_2,a_3$ and any integer $b$,
\[
  \#\{(n_1,n_2,n_3)\in S^3:a_1n_1+a_2n_2+a_3n_3=b\}
       \le \Psi^2 T^{-\sigma/2}.
\]
Indeed, with $\e(t)=\exp(2\pi i t)$ and $F(t)=\sum_{n\in S}\e(nt)$, orthogonality and H\"older's inequality bound the count by $\|F\|_4^2\|F\|_2$ on the unit circle, since integer dilations by nonzero coefficients preserve these norms. Using exponent $4$ for each of four factors similarly bounds the solution count for any four nonzero coefficients and any right-hand side by $\Psi^3T^{-\sigma}$.

\paragraph{Method.}
Following the divisor approach of \citet{HMS}, I test whether $n_1+n_2-n_3$ can be smooth by extracting a divisor $q$ of $n_4$. After a preliminary exclusion, $q$ can be made squarefree and coprime to $n_1n_2n_3$. The key is to retain \emph{two} factors of each remaining variable modulo $q$. If the products of these factors have nearly maximal additive energy, many popular products lie in a set of small additive doubling. Their popularity forces large multiplicative energy in the same set. A second extraction then contradicts the squarefree sum--product theorem of \citet*{BGS}. \Cref{sec:mod} quantifies the losses in both extractions.

\paragraph{Short intervals.}
Write $\Sp_Z(n)=\prod_{p\le Z}p^{\ord_p(n)}$ for the largest $Z$-smooth divisor of $n$. The interval $(x,x+H]$ contains a multiple of every positive integer $d\le H$. The next result gives smooth divisors exceeding $H$ by a power of the smoothness bound.
\begin{theorem}\label{gain}
There is an absolute $\beta\in(1/2,3/5)$ with the following property. Fix $0<\eps<1/2$ and $0<\delta<1$. For sufficiently large $X$ put
\[
 L=\log X,\qquad L^\eps\le s\le L^{1-\eps},\qquad H=e^s,\qquad Z=\exp(s^\beta).
\]
There is a constant $c_\delta>0$ such that for every real $x\in[X,2X]$ at least $H^{1-\delta}$ distinct integers $n\in(x,x+H]$ satisfy
\begin{equation}\label{extra}
                         \Sp_Z(n)> H Z^{c_\delta}.
\end{equation}
For each prescribed positive integer $h\le Z^{c_\delta}$, these integers can also be required to have a $Z$-smooth divisor $d\in(1.01H,1.02H)$ with $h\mid n/d$.
\end{theorem}
The integers may depend on $x$ and $h$. Taking $\delta=1/2$ gives the assertion in the abstract. Since $s^\beta=o(s/\log L)$, the same lower bound in \eqref{extra}, with the same right-hand side, holds for the larger smoothness cutoff $H^{1/\log L}$. \Cref{gain} concerns the size of one smooth divisor, not the largest prime factor of $n$.

The connection between the two theorems is a bilinear exponential sum. I construct divisors with reciprocals proportional to $uv$, where $u,v$ range over two lists of smooth integers up to $T$. For the desired parameters each list has fewer than $T^{1/2}$ elements. Passing to differences in both variables brings in the additive energies instead of just the sizes of the lists. This is where the power saving in \Cref{energy} is used.

% ============================================================
\section{Smooth factors in residue classes}
% ============================================================
All logarithms are natural. Until the end of \Cref{sec:integer} put
\[
 K=\frac{\log y}{\log\log T},\qquad \theta=1-\frac1K,\qquad
 \theta_\pm=1-\frac1{K_\pm}.
\]
Thus $0<\theta_-\le\theta\le\theta_+<1$. All $o(1)$ terms in these sections are uniform in this range as $T\to\infty$, and in the indicated moduli and residues. I use the estimates
\begin{equation}\label{count}
 \Psi(V,y)\le V^\theta T^{o(1)}\quad (1\le V\le T^2),
 \qquad \Psi(T,y)=T^{\theta+o(1)} .
\end{equation}
In fact, Rankin's bound at $\theta$ gives the first assertion because
\[
 \log\prod_{p\le y}(1-p^{-\theta})^{-1}
   \ll \sum_{p\le y}p^{-\theta}
   \ll \frac{y^{1-\theta}}{\log y}=o(\log T)
\]
by partial summation and the prime number theorem. For the reverse bound at $T$, take all products of $k=\lfloor\log T/\log y\rfloor$ distinct primes in $(y/2,y]$. There are $m\asymp y/\log y$ available primes, and
$\log\binom{m}{k}\ge k\log(m/k)=(\theta+o(1))\log T$.

Let $T^{1/6}\le q\le T^{1/4}$. In this range $T^{o(1)}=q^{o(1)}$ and $y=q^{o(1)}$. Set
\[
 A=A(q)=\{a\in S(q,y):(a,q)=1\}, \qquad N=q^\theta.
\]
I identify $A$ with its image in the unit group $(\ring)^\times$; the reduction map is injective on $[1,q]\cap\Z$. For every $r\mid q$ and every class $b$ modulo $r$,
\begin{equation}\label{fiber}
  |\{a\in A:a\equiv b\bmod r\}|\le (q/r)^\theta q^{o(1)} .
\end{equation}
For $r=1$ use \eqref{count}. For $r>1$ there is at most one $a<r$ in the class. If $a\ge r$, multiply its prime factors in a fixed order and let $u$ be the last partial product not exceeding $r$, allowing the empty product. Then $r/y\le u\le r$, since a next factor, if needed to cross $r$, is at most $y$. Write $a=uv$. Given $v\le qy/r$, the class of $u$ modulo $r$ is fixed, since $(v,r)=1$. The interval $1\le u\le r$ contains just one representative. Thus there are at most $1+\Psi(qy/r,y)$ possibilities, proving \eqref{fiber}.

% ============================================================
\section{Additive energy of the product distribution}\label{sec:mod}
% ============================================================
For a function on $\ring$, I use counting measure for all norms and the unnormalised additive convolution $(f*g)(z)=\sum_w f(w)g(z-w)$. Define
\[
 \mu(z)=N^{-2}\#\{(a,b)\in A^2:ab\equiv z\bmod q\}.
\]
Its mass need not be one. By \eqref{count} and \eqref{fiber},
\begin{equation}\label{basic}
 \|\mu\|_1\le q^{o(1)},\qquad
 \max_b\sum_{z\equiv b\bmod r}\mu(z)\le r^{-\theta}q^{o(1)}
       \quad(r\mid q).
\end{equation}
Indeed, for fixed first factor in $A$, the product condition specifies one residue class for the second factor modulo $r$. Taking $r=q$ gives $\|\mu\|_\infty\le N^{-1}q^{o(1)}$.

I recall the two combinatorial inputs in the forms used below.
\begin{itemize}
\item In an abelian group, if $E_+(B)\ge |B|^3/J$ with $J\ge1$, there is $B'\subseteq B$ such that
\begin{equation}\label{bsg}
 |B'|\gg J^{-1/2}|B|,\qquad |B'+B'|\ll J^8 |B'|.
\end{equation}
Indeed, \citet*[Theorem~1.2]{RS}, with their parameter set to $1/4$, give $|B'-B'|\ll J^4|B'|$ and the stated size. Apply the Pl\"unnecke inequality $|C+C|\le |C-C|^2/|C|$ (see \citet[Theorem~1.1]{Pet} with $A=-C$, $B=C$). The same statement holds in multiplicative notation.
\item Fix $\kappa=\frac12\min(\theta_-,1-\theta_+)$. \citet*[Theorem~1.3]{BGS}, with $\delta_1=\delta_2=\kappa$, give $\rho>0$ as follows. For sufficiently large squarefree $q$, suppose $C\subseteq\ring$ satisfies
\begin{equation}\label{proj}
 |C|<q^{1-\kappa},\qquad
 |\pi_r C|>r^\kappa\quad(r\mid q,\ r>q^{\kappa/3}),
\end{equation}
where $\pi_r$ denotes reduction modulo $r$. Then $|C+C|+|CC|>q^\rho|C|$.
\end{itemize}

\begin{lemma}\label{mod}
Put $\nu=\min(\kappa^2,\rho)/500$. For all sufficiently large $T$ and every squarefree $q$ in the above range,
\begin{equation}\label{flat}
                  \|\mu*\mu\|_2^2\le N^{-1}q^{-\nu}.
\end{equation}
\end{lemma}
\begin{proof}
Suppose instead that $\|\mu*\mu\|_2>N^{-1/2}q^{-\nu/2}$. The argument below concerns sufficiently large $q$; all implied constants are independent of $q$.

\smallskip\noindent\textit{Removing small weights.}
Let $B=\{z:\mu(z)\ge N^{-1}q^{-2\nu}\}$ and write $f=\mu 1_B$, $g=\mu-f$. By \eqref{basic},
\[
 |B|\le Nq^{2\nu+o(1)},\qquad
 \|g\|_2^2\le \|g\|_\infty\|\mu\|_1\le N^{-1}q^{-2\nu+o(1)} .
\]
Young's inequality gives $\|\mu*\mu-f*f\|_2\le 2\|\mu\|_1\|g\|_2$, which is $o(N^{-1/2}q^{-\nu/2})$. Expanding the norm of $f*f$ as a weighted count, I obtain
\[
 N^{-1}q^{-\nu}/4\le\|f*f\|_2^2
       \le \|\mu\|_\infty^4 E_+(B).
\]
Consequently $E_+(B)\ge N^3 q^{-\nu-o(1)}$ and $|B|\ge Nq^{-\nu/3-o(1)}$.

\smallskip\noindent\textit{Additive extraction.}
Since $|B|^3/E_+(B)\le q^{7\nu+o(1)}$, \eqref{bsg} gives $B_1\subseteq B$ with
\begin{equation}\label{first}
 |B_1|\ge Nq^{-4\nu},\qquad |B_1+B_1|\le Nq^{58\nu+o(1)}.
\end{equation}
For the first inequality the loss in units of $\nu$ is at most $1/3+7/2+o(1)<4$; the second uses $2+8\cdot7=58$.

\smallskip\noindent\textit{Multiplicative extraction.}
The support of $\mu$ consists of units. Every $z\in B_1$ has at least $Nq^{-2\nu}$ representations as a product of two elements of $A$. In $(\ring)^\times$ put
\[
 F(b)=\#\{(z,a)\in B_1\times A:za^{-1}=b\}.
\]
Then $\sum_{b\in A}F(b)\ge N^2 q^{-6\nu}$. Two applications of Cauchy--Schwarz give
\[
 N^3 q^{-12\nu-o(1)}
    \le \frac{(\sum_{b\in A} F(b))^2}{|A|}
    \le \sum_{b\in(\ring)^\times} F(b)^2
    \le E_\times(B_1)^{1/2}E_\times(A)^{1/2}.
\]
For the last inequality group the solutions to $z_1/z_2=a_1/a_2$ by the common ratio. The elementary bound $E_\times(A)\le |A|^3\le N^3q^{o(1)}$ yields
\[
 E_\times(B_1)\ge N^3q^{-24\nu-o(1)},\qquad
 |B_1|^3/E_\times(B_1)\le q^{30\nu+o(1)} .
\]
Applying \eqref{bsg} in the unit group gives $C\subseteq B_1$ with
\[
 |C|\ge Nq^{-20\nu},\qquad |CC|\le q^{240\nu+o(1)}|C|.
\]
Indeed $4+30/2<20$. Since $C+C\subseteq B_1+B_1$, \eqref{first} also gives $|C+C|\le q^{78\nu+o(1)}|C|$.

\smallskip\noindent\textit{Checking every projection.}
The mass of $C$ is at least $|C|N^{-1}q^{-2\nu}\ge q^{-22\nu}$. By \eqref{basic},
\[
 |\pi_r C|\ge r^\theta q^{-22\nu-o(1)}\qquad(r\mid q).
\]
For $r>q^{\kappa/3}$ one has $r^{\theta-\kappa}\ge q^{\kappa^2/3}$ and $22\nu<\kappa^2/3$. Also $|C|\le Nq^{2\nu+o(1)}<q^{1-\kappa}$ since $\theta\le1-2\kappa$. Thus \eqref{proj} holds, whereas $240\nu<\rho$ contradicts the sum--product conclusion.
\end{proof}

For units $c_1,c_2,c_3$ modulo $q$ it follows that
\begin{equation}\label{triple}
 \sum_{\substack{z_1,z_2,z_3\in\ring\\ c_1z_1+c_2z_2=c_3z_3}}\!
       \mu(z_1)\mu(z_2)\mu(z_3)
       \le N^{-1}q^{-\nu/2+o(1)} .
\end{equation}
In fact let $\mu_c(z)=\mu(c^{-1}z)$ and $\widehat f(j)=\sum_{z\in\ring}f(z)\e(jz/q)$. By Parseval and Cauchy--Schwarz,
\[
 \|\mu_{c_1}*\mu_{c_2}\|_2^2
  =q^{-1}\sum_{j\in\ring}|\widehat\mu(c_1j)|^2|\widehat\mu(c_2j)|^2
  \le q^{-1}\sum_{j\in\ring}|\widehat\mu(j)|^4=\|\mu*\mu\|_2^2,
\]
because multiplication by a unit permutes frequencies. The left side of \eqref{triple} is the inner product of that convolution with $\mu_{c_3}$, whose $\ell^2$ norm is at most $(\|\mu\|_1\|\mu\|_\infty)^{1/2}$. Apply \eqref{flat} and \eqref{basic}.

% ============================================================
\section{From congruences to additive energy}\label{sec:integer}
% ============================================================
\begin{proof}[Proof of \Cref{energy}]
Consider $n_1+n_2=n_3+n_4$ with $n_i\in S(T,y)$. I first remove the following cases:
\begin{enumerate}
\item some $n_i<T^{4/5}$;
\item $\gcd(n_i,n_4)\ge T^{1/20}$ for some $i\le3$;
\item $b^2\mid n_4$ for some $b\ge T^{1/20}$.
\end{enumerate}
The first costs at most $4T^{(2+4/5)\theta+o(1)}$, since two more variables determine the last. For the second, count the pair divisible by a common smooth $b$ and choose one further variable freely. For the third, count $n_4$ divisible by $b^2$ and choose two more variables freely. Each of these last two bounds is
\[
 \ll T^{3\theta+o(1)}
     \sum_{\substack{T^{1/20}\le b\le T\\ P^+(b)\le y}} b^{-2\theta}
 \le T^{3\theta-\theta/20+o(1)}
\]
by dyadic subdivision and \eqref{count}.

More precisely, the second count is bounded by $3\Psi(T,y)\sum_{b\le T}\Psi(T/b,y)^2$, while the third is bounded by $\Psi(T,y)^2\sum_{b\le\sqrt T}\Psi(T/b^2,y)$, with $b$ smooth and $b\ge T^{1/20}$ in both sums. On $W\le b<2W$ the sum of $b^{-2\theta}$ costs at most $W^{-\theta}T^{o(1)}$.

For each remaining solution, write $n_4=b^2 f$ with $f$ squarefree, taking $b=\prod_{p\mid n_4}p^{\lfloor \ord_p(n_4)/2\rfloor}$. Then $f\ge T^{7/10}$. Removing from $f$ all primes dividing $n_1n_2n_3$ costs a factor of at most $\prod_{i=1}^3\gcd(n_i,n_4)<T^{3/20}$. The remaining product exceeds $T^{11/20}$. Multiply the remaining primes until the running product first reaches $D=T^{1/5}$. This gives
\[
      D\le q\le Dy,\quad q\mid n_4,\quad q\text{ squarefree},
      \qquad (q,n_1n_2n_3)=1 .
\]
In particular $q$ is in the range of \Cref{mod}. There are at most $D^{\theta+o(1)}$ possible $q$ by \eqref{count}.

Fix one such $q$. For $1\le i\le3$ extract successively two factors of $n_i$ in $[q/y,q]$, as in the proof of \eqref{fiber}; there is enough room since $n_i\ge T^{4/5}>q^2$. Thus
\[
 n_i=a_i b_i c_i,\qquad a_i,b_i\in A(q),\qquad
 c_i\in S(Ty^2/q^2,y),\quad (c_i,q)=1 .
\]
For fixed $c_1,c_2,c_3$ the necessary congruence is
\[
 c_1 a_1b_1+c_2 a_2b_2\equiv c_3 a_3b_3\pmod q .
\]
Allowing all pairs in $A^2$, even those outside the extraction intervals, the number of sextuples is $N^6$ times the left side of \eqref{triple}, hence at most $q^{5\theta-\nu/2+o(1)}$. No additional count of $n_4$ is needed: the three factorizations determine it uniquely. Each original solution is represented at least once, and repeated representations only increase the upper bound. By \eqref{count}, the contribution per modulus is at most
\[
 (T/q^2)^{3\theta} T^{o(1)} q^{5\theta-\nu/2}
       =T^{3\theta+o(1)} q^{-\theta-\nu/2}.
\]
Since $q\ge D$, the factor $q^{-\theta}$ offsets the count of $D^{\theta+o(1)}$ possible moduli. The remaining saving is $D^{-\nu/2}=T^{-\nu/10}$. Including the discarded cases and using \eqref{count}, I obtain \eqref{en} with, for example,
\[
                     \sigma=\min(\theta_-/40,\nu/20).
\]
This choice depends on the expansion exponent $\rho$ in \citet{BGS}; I do not assign it a numerical value.
\end{proof}

% ============================================================
\section{The interval application: joint distribution}
% ============================================================

I now apply \Cref{energy} with $K_-=3/2$, $K_+=5/2$. Fix its saving $\sigma$, decreased if necessary so that $0<\sigma<1/10$, and put
\[
  \eta=\sigma/8,\quad \beta=1/2+\eta,\quad
  \tau=\sigma/200,\quad \theta=1-\beta .
\]
In the rest of the paper $\theta$ denotes this fixed number. Take the parameters of \Cref{gain} with this choice of $\beta$, and put
\[
 B=\delta s/10,\quad T=\exp(B^\beta),\quad R=T^\tau,
 \qquad \lambda=1.015 .
\]
Then $\log T=o(B)$, $R$ exceeds any fixed power of $L$, and $R^{100}<Z$ since $\log R=\tau(\delta/10)^\beta s^\beta$. In what follows the implied constants may depend on $\eps,\delta$ and the fixed choice of $\sigma$.

For $d>H$ put $q_d(x)=\lfloor x/d\rfloor+1$ and $t_d(x)=(d q_d(x)-x)/H$. Then $t_d(x)\le 1$ means that the next multiple lies in the desired interval.
\begin{proposition}\label{main}
There is a set $\F$ of distinct positive integers, independent of $x$, of size at least $H e^{-4B}$, with
\[
    P^+(d)\le Z,\qquad |d/H-\lambda|\le 10R^{-3}\quad(d\in\F).
\]
In particular $1.01H<d<1.02H$. Uniformly for every real $x\in[X,2X]$, every $1\le m\le R^3$, every residue $b\bmod m$, and every interval $I\subseteq[0,1]$ of length at least $1/R$,
\begin{equation}\label{eq}
 \#\{d\in\F:t_d(x)\in I,\ q_d(x)\equiv b\bmod m\}
   =\frac{|\F|\,|I|}{m\lambda}\big(1+O(R^{-2})\big).
\end{equation}
For each such choice there are at least $H e^{-4B}$ \emph{distinct integers} $d q_d(x)$ satisfying the two tests.
\end{proposition}

The proposition concerns a selected family, not the set of all smooth integers in the strip. The last bound is a lower bound, not an assertion that all the representations in \eqref{eq} are distinct.

\begin{proof}[Deduction of \Cref{gain}]
Choose $c_\delta=\tfrac12\tau(\delta/10)^\beta$, so that the upper bound on $h$ is $R^{1/2}\le R/4$ for large $X$. Choose $m=h\lfloor R/h\rfloor$, so $3R/4\le m\le R<Z$. Apply \Cref{main} with $b=0$ and $I=[0,1]$. The product $dm$ divides $n$ even if $(d,m)>1$, and every prime factor of $dm$ is at most $Z$. Thus $\Sp_Z(n)\ge dm> HR^{1/2}$. Finally $H e^{-4B}=H^{1-2\delta/5}\ge H^{1-\delta}$.
\end{proof}

\subsection{Two lists of divisors}
To produce a bilinear phase in $x/d$, I choose $d$ proportional to $M/(uv)$ with $u$ and $v$ supported on disjoint sets of primes. The following lists permit a short range for $d$ without losing the saving in \eqref{en}.

\begin{lemma}\label{lists}
There are a squarefree $M$ with $\log M=(2+o(1))B$, positive $U,V\le T$ and sets of integers
\[
 \U\subset[U,(1+R^{-3})U]\cap[1,T],\qquad
 \V\subset[V,(1+R^{-3})V]\cap[1,T]
\]
such that the products $uv$ are distinct divisors of $M$. All prime factors of $M$ lie in $(B,3B]$. For $\mathcal C=\U,\V$ one has
\begin{equation}\label{size}
 |\mathcal C|\ge T^{\theta-4\tau},\qquad
 \frac{E_+(\mathcal C)}{|\mathcal C|^4}\le T^{-\theta-\sigma+16\tau+o(1)} .
\end{equation}
\end{lemma}
\begin{proof}
Take $M$ to be the product of primes in $(B,3B]$ and $k=\lfloor\log T/\log(3B)\rfloor$. Use products of $k$ distinct primes from $(B,2B]$ for one list and from $(2B,3B]$ for the other. The prime number theorem gives the assertion about $M$. Each list has at least
\[
    \left(\frac{B}{2k\log B}\right)^k=T^{1-\beta+o(1)}
\]
members. Each individual list lies in $[1,T]$. Partition $[1,T]$ into $O(R^3\log T)$ intervals of successive endpoint ratio $1+R^{-3}$, clipping the last one, and keep a largest class from each list. This gives the size bound and uniqueness follows from disjoint prime ranges. Since
$\log(3B)/\log\log T=1/\beta+o(1)$ lies between $3/2$ and $5/2$, \Cref{energy} and \eqref{count} bound each energy by $T^{3\theta-\sigma+o(1)}$. Division gives \eqref{size}.
\end{proof}

\subsection{Separating the frequencies}

A single auxiliary prime $p$ would leave a problem: in reducing a rational approximation with numerator divisible by $p$, the same $p$ might cancel against the denominator. I use a sequence of independent prime choices. Each cancellation shrinks the denominator available at the preceding level. Write $\|\cdot\|$ for distance to the nearest integer.

Put
\[
  Q=4 T R^6,\qquad
  t=1+\left\lceil\frac{\log Q}{12\log R}\right\rceil,\qquad
  \Delta=(T R^{24})^{-1}.
\]
Thus $t=O_\tau(1)$ and $Q/R^{12t}<1$. There are disjoint prime sets $\mathcal P_1,\ldots,\mathcal P_t$, each of size at least $R^8$, in a common interval
\[
          [P,(1+R^{-3}/t)P]\subseteq[R^{12},2R^{12}].
\]
Indeed partition the dyadic range into $O(tR^3)$ intervals of successive endpoint ratio $1+R^{-3}/t$, clipping the last interval. By the prime number theorem one part has $\gg R^9/(t\log R)$ primes. If the last interval is selected and is clipped, extend it to the left to reach the given ratio. Split the selected primes into $t$ groups. This needs no prime number theorem in short intervals. Let $\mathcal B$ be the set of all $b'=p_1\cdots p_t$ with $p_i\in\mathcal P_i$. The parametrization is injective.

\begin{lemma}\label{prime}
For each real $\xi$ with $X^{2/3}\le\xi\le 2X$, all but an $O(R^{-7})$ fraction of $b'\in\mathcal B$ satisfy, simultaneously for integers $1\le h\le R^6$, $1\le m\le R^3$ and $1\le j\le 4T$,
\begin{equation}\label{sep}
         \left\|\frac{hj\xi}{m b'}\right\|\ge\Delta .
\end{equation}
The exceptional subset can depend on $\xi$.
\end{lemma}
\begin{proof}
A node after $i$ choices has value $z=\xi/(p_1\cdots p_i)$. All values are between $\sqrt X$ and $2X$, since $t\log(2R^{12})=O(\log T)=o(L)$. Call the node bad if some positive integer $q$ satisfies
\[
       q\le Q_i=Q/R^{12(t-i)},\qquad \|qz\|< R^3\Delta .
\]
The root is not bad, since $Q_0<1$. Failure of \eqref{sep} implies the leaf is bad, taking $q=hj$ and multiplying the near-integer relation by $m$.

Fix a nonbad node at level $i<t$. For each prime $p\in\mathcal P_{i+1}$ leading to a bad child, choose $q\le Q_{i+1}$ and $r\in\Z$ with
\[
            |qz-pr|<pR^3\Delta\le 2 R^{15}\Delta .
\]
All fractions $pr/q$ so obtained are the same: their cross differences have absolute value at most $4Q R^{15}\Delta=16R^{-3}<1$ and are integers. Moreover $p\nmid q$. Otherwise division by $p$ would give
\[
             q/p\le Q_i,\qquad |(q/p)z-r|<R^3\Delta,
\]
contrary to the choice of parent. Thus every such $p$ divides the numerator of the common fraction in lowest terms. This numerator is positive and at most $X^2$ since $Q=X^{o(1)}$ and $\sqrt X\le z\le2X$. There are at most $O(L)$ choices of $p$.

Count leaves by the first bad node on their path. The fraction with any bad node is $O(tL/R^8)=O(R^{-7})$, because $\log L=o(\log R)$ and $t=O_\tau(1)$. This proves the lemma.
\end{proof}

\subsection{Bilinear cancellation and discrepancy}

For $b'$ passing \Cref{prime}, $1\le m\le R^3$, put $\alpha=\xi/(mb')$. For $1\le h\le R^6$ I claim
\begin{equation}\label{bilin}
    \left|\E_{u\in\U,v\in\V}\e(h\alpha uv)\right|
                    \ll R^{-11}.
\end{equation}
Write $f(r)=\Pr(u-u'=r)$ and $g(l)=\Pr(v-v'=l)$ for independent uniform choices from the two lists. Two applications of Cauchy--Schwarz give
\[
 \left|\E_{u,v}\e(h\alpha uv)\right|^4
 \le \E_{u,u'}\left|\E_v\e(h\alpha (u-u')v)\right|^2
 =\sum_{r,l}f(r)g(l)\e(h\alpha r l).
\]
The points $h\alpha r$ for integral $|r|\le T$ are $\Delta$-separated modulo one by \eqref{sep}. Thus
\[
 \sum_{|l|\le T}\left|\sum_r f(r)\e(h\alpha rl)\right|^2
       \ll (T+\Delta^{-1}\log(2T))\|f\|_2^2 .
\]
Indeed the diagonal costs $O(T)$ per row; the off-diagonal geometric sums have absolute values bounded by a constant times $\|h\alpha(r-r')\|^{-1}$. The $j$th closest other point is at distance $\gg j\Delta$, and $2|f(r)f(r')|\le f(r)^2+f(r')^2$ suffices to sum the rows. Cauchy--Schwarz in $l$ therefore bounds the fourth power in question by
\[
 \ll (T R^{24}\log(2T))^{1/2}\|f\|_2\|g\|_2
 \le T^{\eta-\sigma+28\tau+o(1)} .
\]
Here $\|f\|_2^2=E_+(\U)/|\U|^4$ and similarly for $g$, so \eqref{size} applies. Since $\eta+72\tau<\sigma$, this proves \eqref{bilin}. Without the energy saving, replacing the normalized energies by reciprocal cardinalities would not suffice when $\theta<1/2$.

For any interval $J$ on the circle, the proportion of pairs $(u,v)\in\U\times\V$ with $\{\alpha uv\}\in J$ is
\begin{equation}\label{dis}
                  |J|+O(R^{-6}).
\end{equation}
Apply the Erd\H{o}s--Tur\'an discrepancy inequality \citep[Chapter~2, Theorem~2.5]{KN} with cutoff $\lfloor R^6\rfloor$: the error is bounded by an absolute constant times $R^{-6}+\sum_{h\le R^6}R^{-11}/h$. The same bound holds for any choice of endpoints, by taking limits.

% ============================================================
\section{Proof of Proposition~\ref*{main}}
% ============================================================
\subsection{Construction of the family}

Let $\ell=\log L$ and
\[
 j_0=\left\lceil\frac{s}{\log Z}\right\rceil=\lceil s^{1-\beta}\rceil .
\]
Two inequalities will be used below: $j_0\ell=o(B)$ since $\ell=o(s^\beta)$, and $j_0=o(\log R)$ since $1-\beta<\beta$. Set
\[
             A_0=\frac{\lambda H UV}{M P^t R^4},
          \qquad A_1=A_0^{1/j_0}.
\]
Here $\log A_0=s-2B+o(B)$ since $\log(UV)+t\log P+4\log R=O(\log T)$. Consequently
\[
 \log A_1=(1-\delta/5+o(1))s^\beta,\qquad
 15\log R=15\tau(\delta/10)^\beta s^\beta .
\]
Since $15\tau<1/10$ and $\delta$ is fixed in $(0,1)$, it follows that $2R^{15}<A_1/2<A_1\le Z$ for large $X$. Let $\A$ consist of all products $a$ of $j_0$ distinct primes in $[A_1/2,A_1]$. Then
\begin{equation}\label{prefix}
    A_0/2^{j_0}\le a\le A_0,\qquad
    |\A|\ge A_0\exp(-O(j_0\ell))=H\exp(-2B+o(B)).
\end{equation}
Indeed there are $\gg A_1/\log A_1$ primes in the indicated range. The binomial lower bound gives
\[
  \log|\A|\ge j_0\log A_1-j_0\log(j_0\log A_1)-O(j_0)
            =\log A_0-O(j_0\ell).
\]

For each $a\in\A$, called a prefix, let $c_a=\lceil R^4 A_0/a\rceil$. Then $c_a\le 1+R^4 2^{j_0}\le R^5$ since $j_0=o(\log R)$. Define
\begin{equation}\label{def}
          \F=\left\{d=a c_a b'\frac{M}{uv}:
          a\in\A,\ b'\in\mathcal B,\ u\in\U,\ v\in\V\right\}.
\end{equation}
Every $M/(uv)$ is an integer. All prime factors are at most $Z$: the prefix primes have this property, the primes of $b'$ are at most $2R^{12}$, and the remaining factors have primes at most $\max(R^5,3B)$. The largest prime range identifies $a$, so $c_a$ is known. The next prime range identifies $b'$. This leaves $uv$ determined, hence $u,v$ individually by \Cref{lists}. Consequently there are no repeated divisors in \eqref{def}.

Finally
\[
          \frac{d}{\lambda H}
           =\frac{a c_a}{A_0 R^4}\frac{b'}{P^t}\frac{U}{u}\frac{V}{v}.
\]
The first factor lies in $[1,1+R^{-4}]$ and the second in $[1,(1+R^{-3}/t)^t]$. The last two lie in $[(1+R^{-3})^{-1},1]$. Since $(1+R^{-3}/t)^t\le \exp(R^{-3})$, this gives the claimed error $10R^{-3}$ in $d/H$. All choices have been made without reference to $x$.

\subsection{Recovering the position and the quotient}
\begin{proof}[Completion of the proof]
Fix $x$ and $a$ and take $\xi=x/(a c_a M)$. This lies between $X^{2/3}$ and $2X$, since $a c_a M=X^{o(1)}$. For each good $b'$ given by \Cref{prime}, the reciprocal coordinate is
\[
           \frac{x}{md}=\frac{\xi uv}{mb'}=\alpha uv .
\]
Write $w=\{x/d\}$ and let $r$ be the representative of $b-1$ modulo $m$ in $\{0,\ldots,m-1\}$. The congruence $q_d(x)\equiv b\bmod m$ is equivalent to $\lfloor x/d\rfloor\equiv r\bmod m$; on that event $\{x/(md)\}=(r+w)/m$. The position is $t_d(x)=(d/H)(1-w)$. If $d/H$ were replaced by $\lambda$, the two conditions would select the interval
\[
                  \frac{r+1-I/\lambda}{m}
\]
in the reciprocal coordinate, of length $|I|/(m\lambda)$. In this notation endpoints corresponding to $w=1$ are excluded. Since $|d/H-\lambda|\le10R^{-3}$, the true position differs from $\lambda(1-w)$ by at most $10R^{-3}$. Use an outer interval obtained by expanding $I$ at both ends by this amount, and an inner one obtained by contracting it, with closed outer and open inner endpoints. Intersect both with $(0,\lambda]$. The corresponding intervals in the $r$th cell $[r/m,(r+1)/m)$ contain and are contained in the true test, respectively. Their lengths differ from $|I|/(m\lambda)$ by $O(R^{-3}/m)$. Thus \eqref{dis} gives the proportion
\[
               \frac{|I|}{m\lambda}+O(R^{-3}/m+R^{-6}).
\]
Averaging over all $b'$ costs at most an additional $O(R^{-7})$. Since $|I|\ge1/R$ and $m\le R^3$, the relative error is $O(R^{-2})$. This holds separately for each prefix $a$. Summation proves \eqref{eq}, and \eqref{prefix} alone gives the lower bound on $|\F|$.

For each prefix the proportion just proved is strictly positive. Choose one such integer $n=dq_d(x)$ for each $a$. Every such $a$ divides $n$. A positive integer at most $3X$ has at most $\log(3X)/\log 2$ prime factors with multiplicity. At most $(\log(3X)/\log 2)^{j_0}=\exp(O(j_0\ell))$ of the prefixes can therefore occur for the same integer. The number of distinct integers is at least $H\exp(-2B+o(B))\ge H e^{-4B}$.
\end{proof}

\subsection{Scope of the interval result}
For $s=L^{1/2+\gamma}$, $0<\gamma<1/2$, the logarithm of the factor gained over $H$ is $c_\delta L^{\beta(1/2+\gamma)}$. Since $\beta<1$, this is $o(\log H)$, not a fixed positive multiple of $\log H$.

\citet*[p.~183, problem~5]{Erdos} asked for the largest $k$ for which some $m\le N$ starts a run $m+1,\ldots,m+k$ in which every term has a prime factor exceeding $k$. The interval question in this problem concerns an \emph{entire} smooth integer. Here $P^+(d)\le Z<H$, but even if $m_0\asymp R^3$ is imposed as a divisor of $q_d(x)$, the remaining integer has
\[
              \log(q_d(x)/m_0)=L-s-3\log R+O(1)=(1-o(1))L.
\]
This gives no bound of the form $P^+(q_d(x)/m_0)\le H$. Conversely, $H$-smoothness alone does not force the large $Z$-smooth divisor in \eqref{extra}.

There is also a limitation to a proof that treats each fixed pair $(a,b')$ in \eqref{def} separately. Since $uv\mid M$ and $M$ is squarefree, there are at most $2^{\pi(3B)}=\exp(O(B/\log B))=H^{o(1)}$ choices of $d$ in such a block, where $\pi$ counts primes. For a fixed $m_0=\lceil H^c\rceil$, $c>0$, a hit with $m_0\mid q_d(x)$ requires a multiple of $dm_0$ in $(x,x+H]$. For a fixed $d$ the measure of such starts in $[X,2X]$ is at most $H(X/(dm_0)+2)$. The proportion of starts covered by the whole block is therefore at most
\[
              H^{o(1)}(H^{-c}+2H/X)=o(1).
\]
This rules out a fixed power modulus in a single block, but does not apply to a union over all prefixes.

% ============================================================

\end{document}